\documentclass[11pt,a4paper]{article}
\newcommand{\AuthorName}{Zerui Chen}
\newcommand{\AuthorID}{0009-0006-6087-0261}
\newcommand{\MailOne}{peanuthaterrr@outlook.com}
\newcommand{\MailTwo}{peanuthaterrr@gmail.com}
\newcommand{\VersionDate}{2027-01-03}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=16pt,headsep=10pt]{geometry}
\usepackage{amsmath,amssymb}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{xcolor,enumitem,titlesec,fancyhdr}
\usepackage[unicode]{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{173451}
\definecolor{detail}{HTML}{13625B}
\hypersetup{pdftitle={Recognizing Hawaiian Earring Cores in Spaces with Euclidean Sheets},pdfauthor={\AuthorName},colorlinks=true,urlcolor=detail,linkcolor=ink,bookmarksopen=true}
\newcommand{\tightlist}{\setlength{\itemsep}{.18em}\setlength{\parskip}{0pt}}
\setlist{leftmargin=1.8em,topsep=.35em}
\titleformat{\subsection}{\sffamily\bfseries\color{ink}\large\raggedright}{}{0pt}{}
\titleformat{\subsubsection}{\sffamily\bfseries\color{detail}\normalsize\raggedright}{}{0pt}{}
\titlespacing{\subsection}{0pt}{12pt plus 2pt}{5pt}
\titlespacing{\subsubsection}{0pt}{10pt}{4pt}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\sffamily\bfseries\color{ink}\LARGE Recognizing Hawaiian Earring Cores in Spaces with Euclidean Sheets\par}
\medskip
{\large\AuthorName\par}
{\small\sffamily\href{https://orcid.org/\AuthorID}{ORCID\enspace\AuthorID}\par}
{\small\ttfamily\href{mailto:\MailOne}{\MailOne}\quad\href{mailto:\MailTwo}{\MailTwo}\par}
\smallskip
{\sffamily\small\color{detail}Revised draft 0.6\quad\VersionDate}
\end{center}
\begingroup\small\noindent\textbf{Abstract.}\enspace
Let \(d\ge3\) and suppose that removing a point \(p\) from a metrizable space \(X\) leaves a topological sum of countably infinitely many copies of \(\mathbb R^d\). How much do the homotopy groups at \(p\) tell us about the way these sheets accumulate there? The compact-sheet core consists of \(p\) and all sheets that become compact upon adjoining \(p\). If \(\pi_j(X,p)=0\) for \(1\le j<d\), inclusion of the core induces isomorphisms on all positive classical and \v{C}ech homotopy groups. In degree \(d\), the sheetwise degrees determine a class uniquely. An integer family occurs precisely when the sheets with nonzero coordinates form a compact set together with \(p\). The natural comparison map in this degree is an isomorphism. If in addition \(\pi_d(X,p)\) is abstractly isomorphic to \(\mathbb Z^{\mathbb N}\), the core is pointed homeomorphic to the standard \(d\)-dimensional Hawaiian earring. Then \(X\) has the homotopy type of the earring exactly when it is path connected and locally path connected.

\par\smallskip\noindent{\sffamily\footnotesize\color{detail}MSC 2020\quad 55Q05, 54F35\qquad Hawaiian earring, local connectivity, \v{C}ech homotopy, degree}\par\endgroup

\subsection{1. The recognition problem}\label{the-recognition-problem}

Join countably infinitely many \(d\)-spheres at a point \(p\). In the usual shrinking wedge, every neighborhood of \(p\) contains all but finitely many whole spheres. Deleting \(p\) leaves a separate copy of \(\mathbb R^d\) for each sphere and removes any visible trace of the shrinking condition. For example, the weak CW topology on a countable wedge gives exactly the same punctured space.

The distinction persists among metrizable spaces. Give the spheres a common radius, use spherical distance within each sphere, and measure distance between different spheres by adding the distances to \(p\). Fix a small \(\varepsilon>0\). A compact set can meet only finitely many spheres at distance at least \(\varepsilon\) from \(p\). Otherwise, choosing one such point on each of infinitely many spheres gives an infinite \(2\varepsilon\)-separated set, contrary to total boundedness.

Consider a based map from \(S^d\) into this metric wedge. On each sphere simultaneously collapse the cap of radius \(\varepsilon\) to \(p\). To do this, take \(2\varepsilon\) smaller than the distance to the antipode. Replace radial distance by zero on \([0,\varepsilon]\), interpolate linearly back to the original distance on \([\varepsilon,2\varepsilon]\), and leave the rest of the sphere fixed. Linear interpolation from the identity to this radial function gives a homotopy. Distances to \(p\) never increase, so the homotopies fit together continuously at \(p\). By compactness of the original image, the resulting map lands in a finite wedge.

A finite wedge of \(d\)-spheres is \((d-1)\)-connected, and its \(d\)th homology is freely generated by the fundamental classes of the spheres. The Hurewicz theorem therefore classifies the maps by their degrees. Any two representatives can be moved into a common finite wedge, and collapsing all the remaining spheres gives a retraction onto that wedge. Thus the degree group of the equal-radius metric wedge is \(\bigoplus_{\mathbb N}\mathbb Z\). For the standard shrinking wedge it is \(\prod_{\mathbb N}\mathbb Z\) {[}EK{]}. We ask how far this abstract product structure forces a shrinking wedge to occur inside the space. We even allow some Euclidean sheets to remain noncompact after adjoining \(p\).

The difference is visible in the single sequence \((1,1,\ldots)\). To realize it on a shrinking wedge, choose disjoint closed balls tending to the basepoint of the domain sphere. Collapse each boundary and map the resulting sphere to the corresponding summand with degree one. Send the rest to \(p\). Continuity at the limit point uses the fact that the entire image of each late ball is small. This suggests keeping track of which subfamilies of sheets shrink together.

Eda and Kawamura computed the first potentially nonzero positive homotopy group of the standard earring {[}EK, Theorem 1.1 and Corollary 1.2{]}. Brazas computed its \v{C}ech homotopy groups in all higher degrees {[}B, Theorem 1.1{]}. For \(n\ge2\) and simply connected compact Hausdorff spaces satisfying \(LC^{n-1}\) and failing semilocal \(\pi_n\)-triviality at exactly one point, Aceti and Brazas show that every comparison-kernel class can be represented in any neighborhood of that point {[}AB, Corollary 5.4{]}. They also record the degree-\(d\) comparison isomorphism for the standard earring {[}AB, Example 7.2{]}. These results motivate a converse problem with an unknown topology at one point. Our first task is to recover the spheres inside that topology. Our second is to determine what the inclusion of those spheres detects.

The ambient spaces also fit into the study of metrizable one-point extensions {[}Ko{]} whenever \(p\) is nonisolated. Our hypotheses allow the isolated case as well. Example 7.2 gives a path connected space that fails to be locally path connected at the added point.

\subsubsection{The space, its coordinates and the main results}\label{the-space-its-coordinates-and-the-main-results}

Write \(I=[0,1]\). Fix any integer \(d\ge 3\). Let \(X\) be a metrizable space, let \(p\in X\), and suppose we are given a homeomorphism
\[
\bigsqcup_{i\in\mathbb N}\mathbb R^d \longrightarrow X\setminus\{p\}.
\]

Write \(c_i\) for the \(i\)th coordinate embedding and \(Y_i=c_i(\mathbb R^d)\). Each \(Y_i\) is open in \(X\). For \(S\subseteq\mathbb N\), put
\[
X_S=\{p\}\cup\bigcup_{i\in S}Y_i,\qquad
J=\{i:X_{\{i\}}\text{ is compact}\},\qquad A=X_J .
\]

Call \(X_{\{i\}}=Y_i\cup\{p\}\) a full sheet. If it is compact, the complement of any relative open neighborhood of \(p\) in it is a compact subset of \(Y_i\). Conversely, a compact subset of \(Y_i\) is closed in the Hausdorff space \(X\), so its complement in the full sheet is an open neighborhood of \(p\). This describes precisely the one-point compactification of \(\mathbb R^d\). Hence each compact full sheet is homeomorphic to \(S^d\). We call \(A\) the \textbf{compact-sheet core}. Compactness here refers to the individual sheets. The equal-radius example shows that their union can fail to be compact. When \(J\) is empty, \(A=\{p\}\).

The set \(X_S\) is closed, since its complement is the union of the remaining Euclidean sheets. Let \(i_S:X_S\to X\) be the inclusion and let \(r_S:X\to X_S\) be the identity on \(X_S\) and take the value \(p\) on all other sheets. Pasting on the closed sets \(X_S\) and \(X_{S^c}\) shows that \(r_S\) is continuous, and \(r_S i_S=\mathrm{id}\). We write \(i=i_J\) and \(r=r_J\). This retraction reduces the isomorphism question for inclusion to surjectivity. Indeed, inclusion followed by retraction induces the identity on every homotopy group, so inclusion already induces an injection.

In particular, a class in the core cannot disappear when we attach the other sheets. Surjectivity asks for more. A based sphere in \(X\) may enter infinitely many noncompact full sheets. To deform it into \(A\) we must control those excursions simultaneously near \(p\). For \v{C}ech classes we must instead produce compatible preimages at the level of covers.

We take the standard earring \(\mathbb H_d\) to be the one-point compactification of \(\mathbb N\times\mathbb R^d\), with the added point denoted by \(\infty\). Here \(\mathbb N\) is discrete. Every neighborhood of \(\infty\) contains all but finitely many of the spheres in their entirety. Indeed, the compact complement of an open neighborhood projects to a compact, hence finite, subset of the discrete space \(\mathbb N\).

\newpage\textbf{Theorem A (Recognition).} Consider the two conditions
\[
\text{(L)}\quad \pi_j(X,p)=0\quad (1\le j<d),
\qquad
\text{(P)}\quad \pi_d(X,p)\cong\prod_{n\in\mathbb N}\mathbb Z .
\]

Under (L), the inclusion \(A\hookrightarrow X\) induces isomorphisms on \(\pi_k\) and on \(\check\pi_k\) for every \(k\ge1\), based at \(p\). Still assuming (L), condition (P) holds if and only if \(J\) is infinite and \(A\) is compact. In this case a single closed pointed embedding \(e:\mathbb H_d\to X\) onto \(A\) induces all the stated isomorphisms from the standard earring.

\textbf{Theorem B (Degrees and comparison).} Assume (L). In the sheet coordinates fixed below,
\[
\pi_d(X,p)\ \xrightarrow[\cong]{D}\
\{z\in\mathbb Z^{\mathbb N}:X_{\operatorname{supp}z}\ \text{is compact}\},
\qquad \Psi_d^X:\pi_d(X,p)\xrightarrow{\cong}\check\pi_d(X,p).
\]

Here \(\operatorname{supp}z=\{i:z_i\ne0\}\). For example, to prescribe degree \(1\) on an infinite set of sheets and zero elsewhere, one must test compactness of the corresponding full sheets taken together. Once their union is compact, Theorem B allows each \(1\) to be replaced by any nonzero integer, with no uniform bound on the absolute values.

The displayed set is a subgroup. The support of a sum is contained in the union of the two supports, so its associated subspace is closed in a union of two compact subspaces. Negation preserves the support.

\textbf{Theorem C (Homotopy type).} Under (L) and (P) the following conditions are equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(X\simeq\mathbb H_d\).
\item
  \(X\) is path connected and locally path connected.
\item
  \(X\) is path connected and \(\check H^1(X;\mathbb Z)=0\).
\end{enumerate}

When condition 2 holds there is a homotopy from \(\mathrm{id}_X\) to \(ir\) fixing every point of \(A\) throughout. Thus \(A\) is a strong deformation retract of \(X\). Condition 1 allows the homotopy equivalence to move the basepoint.

In Theorem A the comparison between classical and \v{C}ech groups is left open in degrees above \(d\). The theorem identifies the two classical groups of \(A\) and \(X\) with one another, and does the same for their two \v{C}ech groups. Theorem B supplies the comparison in degree \(d\). Theorem C concerns a further step, from isomorphisms of groups to a deformation of \(X\) itself. Example 7.2 explains where this step can fail.

\subsubsection{Conventions and proof strategy}\label{conventions-and-proof-strategy}

Together with {[}EK{]}, Theorem A implies that, within this class of punctured spaces, agreement of the first \(d\) positive homotopy groups with those of \(\mathbb H_d\) is equivalent to agreement in every positive degree. Here the initial isomorphisms are abstract. No choice of generators or identification of individual sheets is part of (P).

Let \(\check\pi_k\) denote the \textbf{\v{C}ech homotopy group defined by pointed open covers}. For each indexed open cover, mark a member containing the basepoint. A refinement assigns to each finer member a containing coarser member, sending the marked member to the marked member. Take the geometric realization of the nerve of the cover, based at the vertex corresponding to the marked member. Points of the nerve are finitely supported barycentric coordinates for which the cover members in the support have a common point. We equip the realization with the weak topology, testing continuity on each finite face. Taking compatible families of homotopy classes over all refinements preserving the marking gives
\[
\check\pi_k(X,p)=\varprojlim_{\mathcal U}
\pi_k\bigl(|N\mathcal U|,v_{\mathcal U}\bigr),\qquad k\ge 1.
\]

The marking keeps track of the basepoint through every change of cover. For instance, for two marked covers take all nonempty pairwise intersections and mark the intersection of the marked members. Both projections then respect the basepoint. This gives common refinements even when several members of either cover contain \(p\).

First consider the choice of refinement map. If the members defining a fine simplex all contain a point \(x\), every coarse member assigned to them still contains \(x\). The images under two choices therefore lie in a single coarse simplex. Straight-line interpolation on that simplex agrees on common faces and fixes the marked vertex. This defines a continuous homotopy because the realization has the weak topology and taking a product with the compact interval preserves the quotient from the disjoint sum of the closed simplices. The two choices induce the same homomorphism.

To construct the comparison map, take a locally finite partition of unity \(\phi\) subordinate to the cover, available by metrizability. At \(p\) the weights might still be spread over several vertices. To concentrate them at the marked vertex \(v\), proceed as follows. Choose a continuous \(\lambda:X\to[0,1]\) supported in the marked member with \(\lambda(p)=1\) and replace the weights by \((1-\lambda)\phi+\lambda v\). At each point \(x\) all members of positive weight contain \(x\). Thus the weights are barycentric coordinates on the nerve, and they send \(p\) to \(v\). Local finiteness ensures that only finitely many vertices occur in a neighborhood of each point, giving continuity into the weak realization.

Changing the partition of unity, or grouping weights of a finer cover according to a refinement map, preserves the common-point condition. Pointwise interpolation gives a based homotopy, so the resulting homomorphisms form a compatible family. We write \(\Psi_k^X:\pi_k(X,p)\to\check\pi_k(X,p)\) for the natural comparison map. On a representing cube the pulled-back weights send the entire boundary to \(v\). In the formalization we choose subordinate weights directly on the cube with this boundary condition. The same interpolation fixes the boundary throughout, giving the same class.

We will use naturality for a based map \(g:X\to Y\) between metrizable spaces. Pull a marked cover of \(Y\) back to \(X\) and send each vertex of the pullback nerve to its original index. The pulled-back weights are subordinate and based, so the same interpolation gives \(\check\pi_k(g)\Psi_k^X=\Psi_k^Y\pi_k(g)\). In Section 6 this identity lets us test a comparison class on individual sheets.

\subsubsection{Sheetwise degrees and the route through the proof}\label{sheetwise-degrees-and-the-route-through-the-proof}

A degree should be readable even before we know whether a given full sheet is a sphere. We therefore use the same compact target for every coordinate.

On the \(i\)th sheet send \(c_i(v)\) to the point of \(\mathbb R^d\cup\{\infty\}\) with coordinate \(v\), and send every other point to \(\infty\). This defines \(q_i:X\to S^d\). An open neighborhood of \(\infty\) has compact complement \(K\) in \(\mathbb R^d\). Its inverse image is \(X\setminus c_i(K)\), which is open since \(X\) is Hausdorff. Open sets missing \(\infty\) are handled directly by the coordinate homeomorphism. Use the standard orientation of \(\mathbb R^d\) on the compactified sphere, so that the identity has degree \(1\). Define
\[
D_i(a)=\deg(q_i\circ f),\quad a=[f]\in\pi_d(X,p),\qquad
D=(D_i)_{i\in\mathbb N},\quad D_J=(D_i)_{i\in J}.
\]

One necessary condition is already visible. If \(D_i([f])\ne0\), then \(q_i f\) must be onto, since missing even one point would make it factor through a contractible punctured sphere. The image of \(f\) therefore contains the whole of \(Y_i\). It also contains \(p\) because \(f\) is based. Consequently \(X_{\operatorname{supp}D([f])}\) is a closed subset of a compact image and is compact. This explains the support condition in Theorem B. The reverse construction will use disjoint balls as in the opening example. The obstacle to injectivity is subtler. A sphere of degree zero on a sheet can still visit that sheet, so its support in the degree group alone gives no control over a null-homotopy.

Sections 2 and 3 refine the topology using path components of open sets and establish local connectivity one degree at a time. Section 4 uses this information to compute the degree group and recognize the core from the abstract product. The relative deformation in Section 5 handles all positive classical homotopy groups. Since changing the topology changes the available open covers, Section 6 treats the transfer of compatible \v{C}ech families separately. Section 7 returns to the original topology to determine the homotopy type.

\subsection{2. Local contraction of loops}\label{local-contraction-of-loops}

A small neighborhood of \(p\) may contain pieces of sheets that cannot be reached from \(p\) within that neighborhood. Consider a map of a cube taking a point to \(p\). The image of a sufficiently small path connected neighborhood of that point lies entirely in the path component of \(p\) in the chosen neighborhood. We first build this restriction into the topology.

Take the path components of open subsets of \(X\) as a basis for a topology on the same underlying set. Indeed, at any point common to two basic sets, the path component of that point in the intersection of the two original open sets lies in both basic sets. Write \(Z=X^{\mathrm p}\) for the resulting space and \(u:Z\to X\) for the identity on points. If \(Y\) is locally path connected, every continuous map \(g:Y\to X\) remains continuous with values in \(Z\). Indeed, given an open set \(O\) in \(X\) containing \(g(y)\), choose a path connected open neighborhood of \(y\) in \(g^{-1}(O)\). Its image lies in the path component of \(g(y)\) in \(O\). In particular, the original paths remain paths after refinement, so \(Z\) is locally path connected. The topology on each open sheet \(Y_i\) is unchanged. Applying the same argument to cubes and the parameter domains of homotopies gives
\[
u_*:\pi_k(X^{\mathrm p},p)\xrightarrow{\cong}\pi_k(X,p)
\quad(k\ge1).
\]

This construction is the locally path-connected coreflection {[}P, Theorems 4.5 and 5.1, Corollary 4.6{]}. We will compare many fillings of loops at once by applying a category argument in a space of maps into \(Z\). For that argument we need a separable complete metric on \(Z\). We first establish metrizability. Choose a compatible metric \(\rho\le1\) on \(X\). For points in the same path component let \(\delta(x,y)\) be the infimum of the \(\rho\)-diameters of the images of paths joining them. Set the distance between distinct components equal to \(1\). Concatenation gives the triangle inequality, and \(\delta\ge\rho\). Write \(C(x,t)\) for the path component of \(x\) in the ball \(B_\rho(x,t)\). For \(0<t<1\) we have
\[
C(x,t/3)\subseteq B_\delta(x,t)\subseteq C(x,t).
\]

Indeed, a path in the smaller ball has diameter at most \(2t/3\). Conversely, a path from \(x\) of diameter less than \(t\) stays in \(B_\rho(x,t)\). Thus \(\delta\) measures proximity by the size of a joining path and induces precisely the refined topology.

In fact, both \(X\) and \(Z\) are Polish, that is, separable and completely metrizable. Take a compatible metric \(\sigma\) on either space. Identify its punctured part with \(\mathbb H_d\setminus\{\infty\}\) and map the space into \(\mathbb H_d\times\mathbb R\) by
\[
x\longmapsto (x,\sigma(x,p))\quad(x\ne p),\qquad
p\longmapsto(\infty,0).
\]

The first coordinate is continuous at \(p\) because compact subsets of the punctured part are closed in the whole space. The first coordinate alone would make every sequence in pairwise distinct sheets converge to \(\infty\). The height \(\sigma(x,p)\) recovers exactly the metric neighborhoods of \(p\), so the pair of coordinates gives an embedding. The graph over the punctured part is relatively closed in the corresponding open cylinder and hence is a \(G_\delta\) set in the product. Adjoining the closed point \((\infty,0)\) still gives a \(G_\delta\) set. The product is Polish since \(\mathbb H_d\) is compact metrizable, and a \(G_\delta\) subspace of a Polish space is Polish.

We say that \(Z\) satisfies \(LC^r\) at \(p\) if for every open neighborhood \(W\) there is a path connected open neighborhood \(p\in V\subseteq W\) such that all the homomorphisms \(\pi_j(V,p)\to\pi_j(W,p)\) for \(1\le j\le r\) vanish. Path connectedness allows us to move the basepoint to any point of \(V\).

Here the two neighborhoods play different roles. We choose \(W\) to bound the size of a filling. We must then find a single \(V\) that works for every sphere of the specified dimensions in \(V\). The filling is allowed to leave \(V\).

The difficulty in passing from \(\pi_1(Z,p)=0\) to \(LC^1\) is that a filling of a small loop may travel far from \(p\). We first show how to modify a given disk to take values in a prescribed neighborhood while retaining its values near \(p\).

\textbf{Lemma 2.1 (Compression).} Let \(T\) be Hausdorff and let \(p\in W\subseteq T\), where \(W\) is open and path connected. For every continuous map \(h:I^2\to T\), there exist an open neighborhood \(V\) of \(p\) and a continuous map \(f:I^2\to W\) such that
\[
h(z)\in V\quad\Longrightarrow\quad f(z)=h(z).
\]

The equality is understood in \(T\). The set \(V\) may depend on \(h\) and \(W\). No homotopy between \(f\) and \(h\) is required.

We will modify two disks and compare their boundaries. Each disk only has to fill its new boundary in \(W\). Preserving the values near \(p\) will let us keep one short boundary interval unchanged.

\textbf{Proof.} Working on \(S^2\) gives access to the planar criterion for simple connectivity of complementary domains. Embed the square in \(S^2\). Extend its two coordinates from this closed subset to the sphere by the Tietze extension theorem and clip them to \(I\) to obtain a retraction. We can compose \(h\) with the retraction and restrict back to the square after compression. It therefore suffices to treat \(h:S^2\to T\). If \(p\notin h(S^2)\), take \(f\) constant at \(p\) and \(V=T\setminus h(S^2)\). Assume henceforth that \(p\in h(S^2)\).

Put \(O=S^2\setminus h^{-1}(\{p\})\). Each path component \(U\) of \(O\) is open in the sphere and closed in \(O\), so \(h(\partial U)\subseteq\{p\}\). The components are pairwise disjoint and cover the compact set \(h^{-1}(T\setminus W)\). Hence only finitely many meet this set. We modify the map on these components in turn.

Fix one such \(U\). Let \(h_U\) agree with \(h\) on \(U\) and take the value \(p\) elsewhere. Pasting on the closed sets \(\overline U\) and \(S^2\setminus U\) gives continuity. Choose a compact connected set \(C\) with
\[
h_U^{-1}(T\setminus W)\subseteq\operatorname{int}C\subseteq C\subseteq U.
\]

For this, cover the compact set on the left by finitely many open disks with closures in \(U\) and join the closures by finitely many arcs in \(U\). Connecting these disks ensures that every complementary domain has connected complement in the sphere.

Let \(D\) be a component of \(S^2\setminus C\). Every other component \(E\) has nonempty boundary with \(\partial E\subseteq C\). Thus \(S^2\setminus D\) is the union of \(C\) and all these \(\overline E\) and is connected. Taking a point of \(C\) as the point at infinity, we see by the planar criterion for simple connectivity that \(D\) is simply connected. If \(D\) is the whole plane it is contractible, and otherwise it is homeomorphic to the open disk by the Riemann mapping theorem. We can therefore deform \(h_U|_D\) in \(W\) to a constant map and move its value along a path in \(W\) to \(p\). Since all the components \(D\) are open, these homotopies combine to give
\[
H:(S^2\setminus C)\times I\to W,\qquad H(z,0)=h_U(z),\quad H(z,1)=p.
\]

The contractions of the different domains may have unrelated behavior near \(C\). We arrange for the time parameter to have reached \(1\) before we get there. Choose a compact neighborhood \(L\) with \(C\subseteq\operatorname{int}L\subseteq L\subseteq U\) and a continuous function \(\tau:S^2\to I\) equal to one on an open neighborhood of \(C\) and zero outside \(L\). Replace \(h\) on \(U\setminus C\) by \(H(z,\tau(z))\) and on \(C\) by \(p\). The new map is constant at \(p\) near \(C\) and agrees with \(h\) on \(U\setminus L\). It is therefore continuous and takes \(U\) into \(W\).

After the finitely many replacements we obtain \(f\). For the union \(S\) of the corresponding compact sets \(L\), we have \(S\subseteq O\) and \(f=h\) off \(S\). Since \(h(S)\) is compact and omits \(p\), we may take \(V=T\setminus h(S)\). \(\square\)

\textbf{Lemma 2.2 (Small loops).} If \(\pi_1(Z,p)=0\), then \(Z\) satisfies \(LC^1\) at \(p\).

\textbf{Proof.} Suppose the conclusion fails. Replacing an open neighborhood witnessing failure by the path component of \(p\) in it gives a path connected open neighborhood \(W\). Along a decreasing basis of path connected open neighborhoods in \(W\), choose based loops \(\gamma_n\) that are nontrivial in \(W\) and shrink to \(p\). Thus every neighborhood of \(p\) contains the images of all but finitely many of the loops.

Applying Lemma 2.1 to the loops separately would give a different \(V\) for each filling, with no guarantee that its boundary loop lies in \(V\). Instead, put infinitely many possible tests on a single boundary. Every \(V\) will contain all sufficiently late tests. The binary choices will allow us to change just one of them.

Put \(t_n=1-2^{-n}\) for \(n\ge0\). For each binary sequence \(\varepsilon\in 2^{\mathbb N}\), traverse \(\gamma_n\) or the constant path on \([t_n,t_{n+1}]\) according as \(\varepsilon_n\) is \(1\) or \(0\), and assign the value \(p\) at \(1\). This gives a continuous loop \(\ell_\varepsilon\) depending continuously on \(\varepsilon\) in the uniform topology. Indeed, after a sufficiently long initial segment, all remaining paths lie in any prescribed small ball about \(p\). By hypothesis each \(\ell_\varepsilon\) admits a filling \(h:I^2\to Z\) with this loop on the bottom edge and the other three edges constant at \(p\).

For cancellation to work, identical boundary segments must still agree after compression. We seek a rule that depends only on the position \(z\) in the square and the value of the filling there, and works for all fillings close to a given one. Fix a filling \(h\) and use Lemma 2.1 to obtain \(f,V\). Choose closed neighborhoods \(A_0,B_0\) of \(p\) with \(A_0\subseteq\operatorname{int}B_0\subseteq B_0\subseteq V\cap W\). Take a continuous function \(\lambda:Z\to I\) equal to one on \(A_0\) and zero off \(\operatorname{int}B_0\). Define \(T_z(x)\) on the open subset
\[
(I^2\times\operatorname{int}A_0)\ \cup\
(I^2\times(Z\setminus B_0))\ \cup\
\bigcup_i\bigl(f^{-1}(Y_i)\times Y_i\bigr)
\]

of \(I^2\times Z\). Use the values \(x\) and \(f(z)\) on the first two pieces respectively. On the piece corresponding to the \(i\)th sheet set
\[
T_z(x)=c_i\!\left((1-\lambda(x))c_i^{-1}(f(z))
                         +\lambda(x)c_i^{-1}(x)\right).
\]

The formulas agree on overlaps and give a continuous map. If \(h(z)\in B_0\setminus\operatorname{int}A_0\), then \(f(z)=h(z)\ne p\), so both points belong to a common open sheet. The domain thus contains the whole graph of \(h\), and \(T_z(h(z))=f(z)\in W\) everywhere. The set \(W\cap Y_i\) need not be convex in sheet coordinates. For this reason we restrict the domain to the preimage of \(W\), an open set still containing the graph.

Give \(C(I^2,Z)\) the compact-open topology. Since \(I^2\) is compact, this is the topology of uniform convergence for any compatible complete metric on \(Z\). The map \((z,g)\mapsto(z,g(z))\) is continuous. Applying the tube lemma to \(I^2\times\{h\}\) gives an open neighborhood \(\mathcal N_h\) of \(h\) in \(C(I^2,Z)\) such that every \(g\in\mathcal N_h\) has graph in this open set. Consequently \(z\mapsto T_z(g(z))\) takes values in \(W\) and agrees with \(g(z)\) whenever \(g(z)\in A_0\).

Since \(C(I^2,Z)\) is Polish, the subspace of all fillings is second countable. Countably many of the neighborhoods \(\mathcal N_h\) therefore cover all fillings. We need two labels differing in one late bit to admit the same rule. To prove this without choosing a filling continuously in the label, keep all possible fillings.

In \(2^{\mathbb N}\times C(I^2,Z)\) the relation prescribing \(\ell_\varepsilon\) on the bottom edge and \(p\) on the other three is closed. Intersecting this relation with \(2^{\mathbb N}\times\mathcal N_h\) gives a Borel set. Its projection onto the label space is analytic. These countably many analytic sets cover \(2^{\mathbb N}\), so at least one is nonmeager. By the Baire property of analytic sets {[}K, Theorem 21.6{]}, it differs from a nonempty open set by a meager set. Choose a nonempty basic cylinder inside that open set, fixing a finite initial segment of the labels. The projection is comeager there.

Fix the corresponding \(\mathcal N_h\) and its rule. Choose \(n\) large enough that the cylinder leaves bit \(n\) free and the image of \(\gamma_n\) lies in \(A_0\). Flipping bit \(n\) is a homeomorphism of the cylinder. The comeager set and its image under the flip meet because the cylinder is a nonempty Baire space. We obtain two labels differing only in this bit, each with a filling in the same \(\mathcal N_h\).

Modify both fillings by the same rule. The three constant edges and the \(n\)th segment are unchanged. The other segments still agree pointwise because both the parameter \(z\) and the original value agree. Write \(\alpha\) and \(\beta\) for the common parts of the modified bottom edges on \([0,t_n]\) and \([t_{n+1},1]\), respectively. Each subdivision point still maps to \(p\), so \(\alpha\) and \(\beta\) are based loops. The two bottom edges therefore represent, in \(\pi_1(W,p)\), the classes
\[
[\alpha][\gamma_n][\beta]\qquad\text{and}\qquad [\alpha][\beta].
\]

Both bound disks in \(W\), so both are the identity. Cancelling on the left and right gives \([\gamma_n]=1\), a contradiction. This cancellation uses only the group axioms, so it also applies when \(\pi_1(W,p)\) is nonabelian. \(\square\)

\subsection{3. From loops to higher local connectivity}\label{from-loops-to-higher-local-connectivity}

In higher degrees we first use homology to bound the number of homotopy classes that a small neighborhood can contribute to a larger one. The binary concatenation of Lemma 2.2 then lets us kill these classes by shrinking again. All homology groups have integer coefficients.

The planar compression argument used a special property of \(S^2\). The replacement in higher degrees is an elementary observation about the labels. If all concatenations represent only countably many classes in the larger neighborhood, some class must occur for two labels differing in a single bit, provided the fibers have the Baire property. We use the local Hurewicz comparison below to obtain exactly this countability.

\textbf{Lemma 3.1 (Local Hurewicz comparison).} Suppose \(r\ge2\) and \(LC^{r-1}\) holds at \(p\) in \(Z\). Every open neighborhood \(B\) of \(p\) contains a path connected open neighborhood \(U\) with the following properties. Based \(r\)-spheres with equal Hurewicz images in \(U\) represent the same class in \(\pi_r(B,p)\). Every class in the image of \(H_r(U)\to H_r(B)\) is represented by a based sphere in \(B\).

\textbf{Proof.} Write \(\iota:U\to B\) for inclusion and \(h_U,h_B\) for the respective Hurewicz maps. We will choose \(U\) and construct a homomorphism \(R:H_r(U)\to\pi_r(B,p)\) satisfying
\[
R h_U=\pi_r(\iota),\qquad h_B R=H_r(\iota).
\]

Even small neighborhoods can have nonzero lower homotopy groups. We can still use \(LC^{r-1}\) to kill these groups by passing to a larger neighborhood. This is why \(R\) has different neighborhoods in its source and target. Its first identity will control the number of homotopy classes in Proposition 3.2. Its second identity will turn localized homology classes back into spheres in Section 4.

Starting with the open path component \(U_r\) of \(p\) in \(B\), apply \(LC^{r-1}\) repeatedly to choose path connected open neighborhoods
\[
U=U_0\subseteq U_1\subseteq\cdots\subseteq U_r\subseteq B
\]

such that each successive inclusion kills homotopy in degrees \(1\) through \(r-1\). Each enlargement gives room to contract the faces in one more dimension. To handle both cycles and their relations we need to go up to dimension \(r+1\).

For each singular simplex \(\sigma\) in \(U\) of dimension at most \(r+1\), we construct a homotopy \(F_\sigma\) starting at \(\sigma\) and restricting on each face to the homotopy already chosen for that face. We use the same choice for every occurrence of a singular simplex. On simplices constant at \(p\) we always use the constant homotopy.

First move each singular vertex to \(p\) along a path in \(U_0\). For \(1\le j<r\), consider a \(j\)-simplex \(\sigma\). Prescribe \(\sigma\) on the bottom of the prism \(\Delta^j\times I\), the face homotopies on the sides, and the constant \(p\) on top. By induction this gives a continuous map of the boundary sphere into \(U_{j-1}\). Based at a point on top, its class vanishes in \(\pi_j(U_j,p)\), so it extends over the prism with values in \(U_j\). In dimensions \(j=r,r+1\) we leave the top unspecified. This lets the \(r\)-dimensional top retain the class we want to measure. In each of these dimensions in turn, retract the prism onto the union of its bottom and sides to extend the homotopy with values in \(B\).

Write \(\sigma'=F_\sigma(-,1)\) for the terminal simplex. Each terminal \(r\)-simplex sends its boundary to \(p\) and thus gives a based sphere on \(\Delta^r/\partial\Delta^r\). Sending \(\sigma\) to the homotopy class of that sphere and extending linearly defines a homomorphism from the singular chain group \(C_r(U)\) to \(\pi_r(B,p)\).

To see that this homomorphism kills boundaries, take an \((r+1)\)-simplex \(\eta\). The terminal map \(\eta'|_{\partial\Delta^{r+1}}\) sends the \((r-1)\)-skeleton to \(p\), so it factors through a finite wedge of \(r\)-spheres, one per face. The quotient map collapsing that skeleton, followed by projection to the \(i\)th sphere, has degree \((-1)^i\) by the boundary orientation. The finite wedge is \((r-1)\)-connected, so its Hurewicz isomorphism identifies the class of the quotient map with the sum of the inclusions with these signs. Thus \(\eta'|_{\partial\Delta^{r+1}}\) represents the alternating sum of the terminal face classes. It also extends over the simplex by \(\eta'\). Contracting the simplex linearly to a boundary vertex chosen as basepoint gives a based null-homotopy. The alternating sum therefore vanishes, and restriction to cycles gives the desired homomorphism \(R\).

For the first identity, write a based sphere as a singular \(r\)-simplex with boundary constant at \(p\) and subtract the constant \(r\)-simplex at \(p\) to obtain a cycle representing its Hurewicz image. The deformation fixes the boundary, and the constant simplex contributes zero, giving \(R h_U=\pi_r(\iota)\).

For the second identity, sum the homotopy prisms of the simplices of a cycle with their coefficients. The sides cancel by compatibility on faces, so the original cycle and the terminal cycle are homologous in \(B\). Relative to \(\{p\}\), each terminal \(r\)-simplex is a cycle representing the Hurewicz image of the corresponding sphere. Since \(r\ge2\), the natural map \(H_r(B)\to H_r(B,\{p\})\) is an isomorphism. This proves \(h_B R=H_r(\iota)\). \(\square\)

\textbf{Proposition 3.2.} Under (L), \(Z\) satisfies \(LC^{d-1}\) at \(p\). If \(\pi_d(Z,p)=0\) as well, it satisfies \(LC^d\).

\textbf{Proof.} Lemma 2.2 starts the induction. Let \(2\le r\le d\), assume \(LC^{r-1}\), and suppose \(\pi_j(Z,p)=0\) for \(1\le j\le r\). Write \(Z_0\) for the path component of \(p\). Then \(H_r(Z_0)=0\) by Hurewicz {[}H, Theorem 4.32{]}.

Given an open neighborhood \(W\), first choose a path connected open neighborhood \(B\subseteq W\) whose inclusion into \(W\) kills positive homotopy groups below degree \(r\).

To count homology classes near \(p\) we will move cycles off the exceptional point, where the topology is known explicitly. For every open neighborhood \(p\in U\subseteq B\), the map \(H_r(U)\to H_r(Z)\) factors through \(H_r(Z_0)\) and hence vanishes. By the long exact sequence of \((Z,U)\), the boundary map \(H_{r+1}(Z,U)\to H_r(U)\) is surjective. Since the closed set \(\{p\}\) lies in the interior of \(U\), excising it leaves relative homology unchanged. Naturality of the boundary map therefore gives a surjection induced by inclusion
\[
H_r(U\setminus\{p\})\twoheadrightarrow H_r(U).
\]

Concretely, lift a class of \(H_r(U)\) to \(H_{r+1}(Z,U)\) and use excision to represent the lift in \((Z\setminus\{p\},U\setminus\{p\})\). Its boundary in the punctured pair maps to the original class.

The punctured neighborhood is a disjoint union of countably many Euclidean open sets. Each has a countable good cover by open balls, since we can use balls with rational centers and radii and all nonempty finite intersections are convex. Paracompactness of the Euclidean open set gives a locally finite partition of unity subordinate to this cover. By the nerve lemma, each open set has the homotopy type of a countable simplicial complex, so its homology groups are countable. Homology takes disjoint unions to direct sums. The surjection above now shows that \(H_r(U)\) is countable.

Choose \(U\subseteq B\) by Lemma 3.1. The homomorphism \(\pi_r(U,p)\to\pi_r(B,p)\) factors through \(H_r(U)\) and has countable image. If no smaller path connected open neighborhood \(V\subseteq U\) makes \(\pi_r(V,p)\to\pi_r(B,p)\) zero, choose based \(r\)-cubes \(g_n:I^r\to U\) shrinking to \(p\), each representing a nonzero class in \(B\). Binary concatenation along the first coordinate as in Lemma 2.2 gives based cubes \(g_\varepsilon\) depending continuously on the label.

Fix a representative \(b\) of each class in the countable image. The labels for which \(g_\varepsilon\) is based homotopic to \(b\) in \(B\) form an analytic set. Indeed, \(B\) is open in the Polish space \(Z\), so \(C(I^r\times I,B)\) is Polish as well. Requiring a homotopy to have ends \(g_\varepsilon,b\) and to be constant at \(p\) on the sides is a closed condition on the pair consisting of the label and the homotopy. Projection to the label space gives the assertion.

By countability, at least one such set is nonmeager. As in Lemma 2.2, flipping a sufficiently late bit yields two cubes homotopic in \(B\) whose labels differ only in this bit. Each separating face has constant value \(p\). Rescaling the common initial and final portions therefore gives based cubes, and cancellation in \(\pi_r(B,p)\) makes the remaining \(g_n\) trivial in \(B\), a contradiction. The required \(V\) thus exists. The composite inclusion through \(B\) into \(W\) kills homotopy in all degrees \(1\) through \(r\), completing the induction. \(\square\)

\subsection{4. The degree group and recognition of the core}\label{the-degree-group-and-recognition-of-the-core}

We now return to a sphere of degree zero on every sheet. We want to move it into smaller and smaller neighborhoods of \(p\) by homotopies that themselves become small. The two requirements have separate homological counterparts. A class must come from \(H_d(U)\) for each open neighborhood \(U\), and two such lifts must agree in \(H_d(U)\). The relative groups in degrees \(d\) and \(d+1\) control these two questions. We work first in \(Z\), with \(q_i\circ u\) as our coordinate maps. We assume (L) except when computing the image in 4.3.

\textbf{4.1. Localizing a cycle.} Let \(U\) be an open neighborhood of \(p\). Excising \(\{p\}\) and decomposing over the open sheets gives
\[
H_j(Z,U)\cong\bigoplus_i H_j(Y_i,Y_i\cap U).
\]

Here the direct sum results from using finite singular chains in the punctured pair. A single singular simplex there lies in one sheet because its domain is connected. The decomposition places no finiteness condition on how many sheets a sphere in \(Z\) can visit near \(p\).

Fix a sheet and put \(O=Y_i\cap U\). By contractibility of \(Y_i\), the \(i\)th summand is isomorphic to \(H_d(O)\) for \(j=d+1\) and to \(H_{d-1}(O)\) for \(j=d\). The former vanishes because every component of the Euclidean open set \(O\) is a noncompact \(d\)-manifold. In degree \(d\) we claim that the local degrees outside \(O\) determine a relative class uniquely. Equivalently, the following homomorphisms have trivial common kernel.
\[
H_d(Y_i,O)\longrightarrow H_d(Y_i,Y_i\setminus\{x\}),\qquad x\in Y_i\setminus O.
\]

A test point may lie on a lower-dimensional face. We first choose a chain whose boundary stays in a finite subcomplex away from all test points. We can then vary the point a little to read off a coefficient of the chain.

Represent the boundary of a relative class by a cycle in \(O\). Its support is compact. In sheet coordinates choose a sufficiently fine locally finite triangulation of \(Y_i=\mathbb R^d\) so that the closed simplices meeting this support, together with their faces, form a finite subcomplex \(K\subseteq O\). By the comparison of singular and simplicial homology on \(K\), replace the cycle by a homologous simplicial cycle in \(K\). Since \(Y_i\) is contractible, the latter bounds a finite simplicial \(d\)-chain \(b\) in the ambient triangulation. The boundary map is an isomorphism, so \(b\) represents the original relative class.

For any open ball \(B\) disjoint from \(K\), the chain \(b\) defines a class in \(H_d(Y_i,Y_i\setminus B)\). The natural map from this group to local homology at each \(x\in B\) is an orientation-preserving isomorphism. Indeed, \(Y_i\setminus\{x\}\) deformation retracts onto \(Y_i\setminus B\) along rays from \(x\), and the relative fundamental class of the closed ball gives the Euclidean orientation at each point. Thus the local degree of \(b\) is constant on \(B\). In the interior of a top-dimensional simplex it equals the coefficient of that simplex with its Euclidean orientation.

The ball \(B\) may meet \(O\). Constancy of the local degree on \(B\) concerns the particular chain \(b\) we have chosen. Only at points \(x\notin O\) do we use this value to test the original relative homology class.

Suppose all the local tests vanish. For each closed top-dimensional simplex meeting \(Y_i\setminus O\), choose a point \(x\) in the intersection. Even if \(x\) lies on a face, we can move slightly from \(x\) into the interior of the simplex within a small ball missing \(K\). Constancy of the local degree shows that the coefficient of this simplex is zero. Hence every nonzero term of \(b\) lies in \(O\), and the relative class vanishes.

Since \(H_{d+1}(Z,U)=0\), the long exact sequence makes \(H_d(U)\to H_d(Z)\) injective.

Now take \(z\in H_d(Z)\). For \(x\in Y_i\setminus U\), the projection \(q_i\circ u\) is a chart near \(x\), and \(x\) is the unique preimage of its image point. By excision and naturality, the local degree of \(z\) at \(x\) is the integer representing \((q_i\circ u)_*z\) in \(H_d(S^d)\). If all sheetwise degrees vanish, the image of \(z\) is therefore zero in every summand of \(H_d(Z,U)\). By exactness, \(z\) comes from \(H_d(U)\).

\textbf{4.2. Injectivity.} Use \(u_*\) to regard \(a\in\ker D\) as a class in \(\pi_d(Z,p)\) and write \(z\in H_d(Z)\) for its Hurewicz image. All sheetwise degrees of \(z\) vanish by naturality. Given a path connected open neighborhood \(W\), Proposition 3.2 allows us to apply Lemma 3.1 with \(r=d\) and \(B=W\), obtaining \(U\subseteq W\). By 4.1, \(z\) comes from some \(z_U\in H_d(U)\). Lemma 3.1 represents the image of \(z_U\) in \(H_d(W)\) by a based sphere. This sphere represents \(a\) in \(Z\), since (L) gives the Hurewicz isomorphism on \(Z_0\) and \(H_d(Z_0)\to H_d(Z)\) is injective. The latter also follows by retracting all other open path components to \(p\).

We now have representatives of \(a\) in arbitrarily small neighborhoods. An arbitrary homotopy in \(Z\) between two such representatives might still leave a fixed neighborhood every time. To make the infinite concatenation continuous, we use the other conclusion of Lemma 3.1. Take a decreasing basis \((W_n)\) of path connected open neighborhoods and choose \(U_n\subseteq W_n\) as above. If two representatives have images in \(U_n\), their Hurewicz images agree in \(H_d(Z)\) and hence in \(H_d(U_n)\) by the injectivity in 4.1. Lemma 3.1 then gives a based homotopy in \(W_n\).

The \(U_n\) need not be nested. Choose a representative \(f_n\) in the open path component of \(p\) in each \(U_n\cap U_{n+1}\). Both \(f_n\) and \(f_{n+1}\) take values in \(U_{n+1}\), so we can join them in \(W_{n+1}\). Put these homotopies on the intervals \([t_n,t_{n+1}]\) of Lemma 2.2 and take the constant value \(p\) at time \(1\). Every neighborhood of \(p\) contains the images of all sufficiently late homotopies, giving continuity at time \(1\). This is a based null-homotopy of \(f_0\). Thus \(a=0\), proving injectivity of \(D\) on \(X\).

\textbf{4.3. The image.} Return to the original topology of \(X\). The computation of the degree image requires no assumption (L). We claim that an integer family \(z\) lies in the image of \(D\) precisely when
\[
\operatorname{supp}z\subseteq J,\qquad
\forall U\text{ open with }p\in U,\quad
\{i:z_i\ne0,\ Y_i\not\subseteq U\}\ \text{is finite}.
\]

The first condition gives a sphere on which to realize each individual integer. The second controls how the realizations fit together at their only possible accumulation point.

If \(z=D([f])\) and \(z_i\ne0\), the map \(q_i\circ f\) is onto, since otherwise it would factor through a contractible punctured sphere. Thus \(f(S^d)\) contains the entire sheet \(Y_i\) and the basepoint \(p\). The full sheet \(X_{\{i\}}\) is closed in \(X\) and therefore compact as a closed subset of this compact image. Given \(U\), the compact set \(f(S^d)\setminus U\) is covered by pairwise disjoint open sheets and can meet only finitely many of them. This gives the second condition.

Conversely, index pairwise disjoint closed balls in the parameter sphere away from its basepoint by the nonzero coordinates, with only the basepoint as a possible accumulation point of the family. For instance, in a chart centered at the basepoint use balls of radii \(2^{-n-3}\) centered at \(2^{-n}e_1\) for sufficiently large \(n\).

For \(i\in J\), the restriction \(q_i|_{X_{\{i\}}}\) is a continuous bijection from a compact space to a Hausdorff space, hence a homeomorphism. On the quotient of the \(i\)th ball by its boundary, with orientation inherited from the parameter sphere, choose a based map of degree \(z_i\) to \(S^d\) and compose it with the inverse homeomorphism. Use the value \(p\) off the interiors of all the balls.

Away from the basepoint, continuity follows from local finiteness and the boundary values. At the basepoint, given \(U\), the second condition ensures that avoiding finitely many closed balls suffices to land in \(U\). After projection to any sheet, only the corresponding ball can contribute a nonconstant map. Collapsing the complement of its interior has degree one, so the resulting degree family is \(z\).

The two conditions are equivalent to compactness of \(X_{\operatorname{supp}z}\). Necessity follows again from closedness of the full sheets and compactness after removing \(U\). Conversely, in any open cover choose a member containing \(p\). This covers all but finitely many full sheets in their entirety, and each remaining sheet is compact.

Resuming assumption (L), we obtain the degree assertion of Theorem B by 4.2. We can make the intermediate cases between the direct sum and the full product explicit by sorting the compact sheets according to the first neighborhood that cuts them.

For a decreasing open neighborhood basis \((U_m)_{m\ge0}\), assign each \(i\in J\) to the block \(E_m\) at the first index for which \(Y_i\not\subseteq U_m\). Every index is assigned since \(\bigcap_m U_m=\{p\}\). The compact sheets that \(U_m\) fails to contain in full correspond exactly to \(E_0\cup\cdots\cup E_m\). Thus compactness of the subunion requires exactly that each block have only finitely many nonzero coordinates, giving
\[
\pi_d(X,p)\cong\prod_{m\ge0}\bigoplus_{i\in E_m}\mathbb Z.
\]

Finite support is required separately in each \(E_m\). One may choose one nonzero coordinate in every nonempty block, even when there are infinitely many such blocks. An infinite block, on the other hand, produces a quotient that detects the failure of compactness.

\textbf{4.4. Applying (P).} The isomorphism in (P) need not preserve the sheet coordinates. To use it, we need an obstruction that can be stated solely in terms of abstract quotients.

Suppose some open neighborhood of \(p\) fails to contain infinitely many compact sheets in full, and write \(F\) for their index set. By 4.3, restriction of the degrees to \(F\) gives a homomorphism \(\pi_d(X,p)\to\bigoplus_{i\in F}\mathbb Z\). It is onto because every finitely supported family on \(F\) can be extended by zero and realized. Since \(F\) is countably infinite, (P) gives a surjection from \(\mathbb Z^{\mathbb N}\) onto \(\bigoplus_{\mathbb N}\mathbb Z\). Precomposition with this surjection would embed the group of homomorphisms from the sum to \(\mathbb Z\) into that from the product to \(\mathbb Z\). A homomorphism from the direct sum can send its basis elements to arbitrary integers, giving uncountably many homomorphisms. By Specker\textquotesingle s theorem {[}S{]}, every homomorphism from the product to \(\mathbb Z\) is a finite integral linear combination of coordinate projections. Only countably many such combinations exist, a contradiction.

Hence every neighborhood of \(p\) contains all but finitely many compact sheets in full, and \(A\) is compact by the criterion in 4.3. If \(J\) were finite, injectivity of the degrees would make \(\pi_d(X,p)\) countable, again contradicting (P).

Conversely, if \(A\) is compact and \(J\) infinite, the subspace corresponding to the support of any integer family on \(J\) is closed in \(A\) and therefore compact. Now 4.2 and 4.3 give (P). The compact Hausdorff space \(A\) is then the one-point compactification of \(J\times\mathbb R^d\), and reindexing gives a pointed homeomorphism from \(\mathbb H_d\) to \(A\).

\subsection{5. A relative deformation}\label{a-relative-deformation}

The degree calculation shows that a noncompact full sheet contributes no degree in dimension \(d\). We now use this vanishing to move maps of arbitrary dimension off all such sheets at once. We must keep the homotopy continuous at \(p\), even for maps entering infinitely many of the discarded sheets.

\textbf{Proposition 5.1.} Assume (L). Let \(S\supseteq J\), let \(Y\) be any locally path connected space and let \(f:Y\to X\) be continuous. If every \(f(y)\) can be joined to \(p\) by a path in \(X\), then
\[
f\simeq i_S r_S f\quad\text{relative to }f^{-1}(X_S).
\]

In particular, the inclusion \(i:A\hookrightarrow X\) induces isomorphisms on all positive classical and \v{C}ech homotopy groups at \(p\). If \(X\) is path connected and locally path connected, then \(A\) is a strong deformation retract of \(X\). We prove the \v{C}ech assertion in Section 6.

Taking \(S=J\) retains just the core. Allowing larger \(S\) specifies which further sheets the deformation must fix. The hypothesis on \(Y\) lets us work in the path refinement, where the part to be removed has one more degree of local connectivity than is available on the whole space. We need precisely that extra degree to extend a homotopy on a \(d\)-dimensional sheet.

\textbf{Extension on a sheet.} Fix a pointed target \((T,p)\). For neighborhoods \(V\subseteq W\) of \(p\), write \(E_q(V,W)\) for the following property. Given a closed \(F\subseteq I^q\), an open \(O\supseteq F\) and a continuous map \(a:O\to V\), there exists a continuous map \(I^q\to W\) agreeing with \(a\) on \(F\). Only the values on \(F\) are prescribed.

The open set \(O\) gives room for the cells meeting \(F\) to fit inside the domain of the data. This formulation is useful for prescribing a map near \(p\), where arbitrary choices made separately on the sheets could destroy continuity.

If \(T\) satisfies \(LC^{q-1}\) at \(p\), every open neighborhood \(W\) contains an open neighborhood \(V\) with \(E_q(V,W)\). Indeed, working backwards from \(W\), choose
\[
V=V_0\subseteq V_1\subseteq\cdots\subseteq V_q=W
\]

so that each \(V_j\) for \(j<q\) is path connected and its inclusion into \(V_{j+1}\) kills all positive homotopy groups through degree \(q-1\).

Subdivide \(I^q\) finely enough that every closed cell meeting \(F\) lies in \(O\). This is possible by compactness of \(F\). Keep \(a\) on the subcomplex formed by these cells and their faces, and send all remaining vertices to \(p\). Join the endpoints of each remaining edge in \(V_0\). At the \(j\)th step, \(2\le j\le q\), the boundary of an unfilled \(j\)-cell maps into \(V_{j-1}\). A path in \(V_{j-1}\) changes its basepoint to \(p\), so the boundary map is null-homotopic in \(V_j\) and extends there. The cells agree along their faces. The largest boundary sphere encountered has dimension \(q-1\), accounting for the upper bound in the hypothesis. If \(T\) is path connected and \(\pi_j(T,p)=0\) for \(1\le j<q\), this also proves \(E_q(T,T)\).

We need the same property on \(D=\mathbb R^d\) with \(q=d\), and on \(D=I\times\mathbb R^d\) with \(q=d+1\). The first domain occurs when constructing maps, the second when joining two maps by a homotopy. In both cases the prescribed set can be unbounded. Two successive enlargements of the target suffice. Choose \(V\subseteq M\subseteq W\) with \(E_q(V,M)\) and \(E_q(M,W)\).

For a compact prescribed set \(F\subset D\), just one step suffices, say from \(V\) to \(M\). Embed \(D\) into \(I^q\) by sending each real coordinate homeomorphically onto \((0,1)\) and leaving time unchanged. Write \(e\) for this embedding. Extend the coordinates of \((e|_F)^{-1}\) from the closed set \(e(F)\) by Tietze\textquotesingle s theorem, clipping the time coordinate to \(I\) if necessary. This gives \(b:I^q\to D\) with \(be|_F=\mathrm{id}_F\). The data \(ab\) on \(b^{-1}(O)\) extend in the required sense at \(e(F)\) by \(E_q(V,M)\). Precomposition with \(e\) gives the desired map on \(D\).

For a general closed \(F\subset D\), the image \(e(F)\) may accumulate on the missing faces of the cube. Instead, we apply the compact case on bounded regions of \(D\). Within one family of disjoint regions the extensions can be chosen independently. A second family fills the gaps while retaining the values already prescribed. Let \(r\) be the norm of the Euclidean coordinate. The open bands
\[
B_{s,n}=\{x:|r(x)-4n-s|<3/2\},\qquad s\in\{0,2\},\quad n\in\mathbb Z
\]

are disjoint for fixed \(s\) and together cover \(D\). Indeed, successive centers in one family are four units apart, and the distance to the nearest even integer is at most one.

Write \(B_s=\bigcup_n B_{s,n}\). Choose an open \(U\) with \(F\subseteq U\subseteq\overline U\subseteq O\). For each \(n\) apply the compact case from \(V\) to \(M\) with prescribed set \(\overline U\cap\{r\le 4n+3/2\}\). Use the resulting map only on \(B_{0,n}\). It agrees with \(a\) on \(U\cap B_{0,n}\), so these maps and \(a|_U\) paste on \(U\cup B_0\). This open set contains the closed set
\[
F'=F\cup(D\setminus B_2).
\]

Now choose an open \(U'\) with \(F'\subseteq U'\subseteq\overline{U'}\subseteq U\cup B_0\). Extend from \(M\) to \(W\) with the compact set \(\overline{U'}\cap\{r\le4n+2+3/2\}\) prescribed. On \(B_{2,n}\) this extension agrees with the preceding data wherever the band meets \(U'\). We can therefore paste it to the preceding map restricted to \(U'\). The resulting domain contains \(F'\cup B_2=D\), and the values on \(F\) have been preserved in both steps.

In applying this argument to a union of sheets with \(p\) adjoined, we prescribe the data on a closed set containing a neighborhood of \(p\), or of \(I\times\{p\}\) for cylinders. The same \(V,M,W\) work for every sheet. The maps obtained separately agree with the given continuous map throughout that neighborhood. Elsewhere continuity follows from openness of the individual sheets.

\textbf{Contracting the discarded part.} Write \(Z_T\) for the subspace of the path refinement \(Z\) on the set \(X_T\). A compact full sheet of \(X\) is a sphere, so its inclusion lifts continuously to \(Z\) by Section 2. Conversely, the forgetful map \(u:Z\to X\) preserves compactness. Thus the compact indices in \(Z\) are exactly \(J\).

Let \(C\) be the path component of \(p\) in \(Z_{S^c}\). We restrict to this component because a contraction to \(p\) would itself give a path from every point to \(p\). The last step of the proof will show that this is all the domain we need. If \(C\) meets a sheet, it contains the whole sheet. Hence \(C\) is closed in \(Z\) and collapsing all sheets outside \(C\) to \(p\) gives a retraction onto \(C\). In particular \(C\) is Polish and locally path connected. For the latter assertion, given a neighborhood in \(C\), take a path connected neighborhood in its inverse image under the retraction and map it back to \(C\). Its image contains the intersection of the chosen neighborhood with \(C\), so it is still a neighborhood.

The inclusion \(C\hookrightarrow Z\) is injective on homotopy groups. Condition (L) gives vanishing on \(C\) through degree \(d-1\). A class in \(\pi_d(C,p)\) has zero degrees on the retained sheets because it misses them. On the discarded sheets the degrees vanish by 4.3, since none of these sheets is compact when completed by \(p\). Injectivity in 4.2 now gives \(\pi_d(C,p)=0\). This extra vanishing allows us to use the last step of Proposition 3.2, giving \(LC^d\) at \(p\) in \(C\). Its proof works for finitely as well as countably many sheets, and the case \(C=\{p\}\) is immediate.

To construct a contraction we will alternate two operations. First make an entire map small while leaving it equal to the identity near \(p\). Then use this agreement to join two successive maps by a homotopy fixed near \(p\). The neighborhood on which we fix the identity may shrink from one step to the next.

Choose a decreasing open neighborhood basis \((W_n)_{n\ge0}\) at \(p\) in \(C\). For each \(n\) take an open \(V_n\subseteq W_n\) small enough for cylinder extension into \(W_n\), and set \(V_{-1}=V_0\). We first construct continuous maps \(g_n:C\to C\) with
\[
g_n=\mathrm{id}\ \text{near }p,\qquad g_n(C)\subseteq V_{n-1}\cap V_n .
\]

The intersection ensures that \(g_n\) is small enough for the homotopies on both sides of it. Use the sheet extension in dimension \(d\) with target neighborhood \(V_{n-1}\cap V_n\). On the smaller open neighborhood supplied by that result take the identity as data, prescribing its values on a closed neighborhood of \(p\) inside it.

Both \(g_n\) and \(g_{n+1}\) take values in \(V_n\). Choose an open neighborhood \(N\) of \(p\) where both are the identity, and a closed neighborhood \(L\subseteq N\) of \(p\). Prescribe these two maps on the end faces of \(I\times C\) and prescribe \((t,x)\mapsto x\) on \(I\times L\). The data are defined on an open neighborhood of this closed set by using disjoint time collars at the ends, constant in time, and the projection on \(I\times N\). They agree on the overlaps because both end maps are the identity on \(N\). In particular the projection there takes values in \(V_n\). Cylinder extension gives a homotopy in \(W_n\) fixing \(p\).

The same argument in the whole target joins \(\mathrm{id}_C\) to \(g_0\), since \(C\) is path connected with vanishing homotopy groups through \(d\). Use the first half of the time interval for this initial homotopy. On \([1-2^{-n-1},1-2^{-n-2}]\) join \(g_n\) to \(g_{n+1}\), and at time \(1\) use the constant map to \(p\). Continuity at time \(1\) follows because the entire tail starting at \(g_n\) lies in \(W_n\).

\textbf{Proof of Proposition 5.1.} Lift \(f\) to \(\tilde f:Y\to Z\) by local path connectedness of \(Y\). Each path from \(f(y)\) to \(p\) lifts as well. After retracting \(Z\) onto \(Z_{S^c}\), the projected path shows that the projected value of \(\tilde f(y)\) lies in \(C\). On \(\tilde f^{-1}(Z_{S^c})\) this projection leaves the value unchanged, so the contraction of \(C\) starts at \(\tilde f\) there. On \(\tilde f^{-1}(Z_S)\) keep \(\tilde f\) fixed. The two closed sets cover \(Y\) and the two homotopies agree over \(p\). Paste them and compose with \(u\) to obtain the stated relative homotopy.

For \(S=J\), apply this to based maps from spheres to get surjectivity on the classical groups. The retraction \(r\) gives injectivity. When \(X\) is path connected and locally path connected we can take \(f=\mathrm{id}_X\), obtaining the strong deformation retraction. \(\square\)

\subsection{6. Compatible families on open covers}\label{compatible-families-on-open-covers}

Assume (L) throughout. The forgetful map \(u:Z\to X\) preserves classical homotopy groups because spheres and their homotopies lift. For \v{C}ech groups we must compare two systems of covers. We first replace each system by a sequence of quotients, then show why components lost in passing to \(Z\) cannot contribute to a compatible family.

\textbf{6.1. A quotient model.} Collapsing a closed neighborhood of \(p\) to a single vertex discards the topology at \(p\) on that scale. We can still recover the information in any fixed marked cover, provided the collapsed neighborhood fits inside the marked member. On each sheet we choose the neighborhood to have a simple enough trace that the quotient admits a cell structure.

For \(T=X\) or \(Z\), choose a decreasing closed neighborhood basis \((K_n)\) at \(p\) such that \(K_{n+1}\subseteq\operatorname{int}K_n\) and each trace \(F_{i,n}=c_i^{-1}(K_n)\) is a locally finite union of closed cubes. To make one such choice inside an open neighborhood, first take a smaller closed neighborhood. In each sheet intersect its trace with the closed annuli of successive integer radii. Cover each compact intersection by finitely many small closed cubes contained in the open trace and in a slightly enlarged annulus. The enlargements can have uniformly bounded width, so the cubes are locally finite on that sheet. Their union over all sheets, with \(p\) adjoined, is closed because its complement is open on each open sheet. Iterating inside a given countable basis gives the required sequence.

For fixed \(i,n\) we need a locally finite triangulation of the whole sheet with \(F_{i,n}\) as a subcomplex. To see why local finiteness of the cubes suffices, start with the unit lattice cubes. Subdivide each using the faces of the finitely many trace cubes that meet it. On common faces take common subdivisions. More precisely, on each lattice face use the common refinement of the subdivisions induced by all incident lattice cubes. Triangulate in increasing order of dimension, extending a prescribed boundary subdivision by coning in each remaining polyhedral cell. Only finitely many subdivisions occur in any fixed lattice cube.

Let \(Q_n:T\to T/K_n\) be the quotient map, and for \(j\ge n\) let \(b_{jn}:T/K_j\to T/K_n\) satisfy \(b_{jn}Q_j=Q_n\). We claim that for \(k\ge1\) there is a natural identification
\[
\check\pi_k(T,p)\cong\varprojlim_n\pi_k(T/K_n,*).
\]

Two steps are involved. We first recover the cover system using all covers of all the quotients. We then show that on each individual quotient the comparison map is an isomorphism. In particular, a countable basis at \(p\) suffices here even though we have made no countability assumption on the covers away from \(p\).

Consider the map \(\check\pi_k(T,p)\to\varprojlim_n\check\pi_k(T/K_n,*)\) induced by the \(Q_n\). Pulling back a marked cover along \(Q_n\) preserves its nerve, including the marked vertex, since \(Q_n\) is onto. These pullbacks suffice for computing the limit on \(T\). Indeed, given any marked cover, choose \(K_n\) inside its marked member. Keep that member and remove \(K_n\) from every other member, omitting empty sets. The new members are open since \(K_n\) is closed. Each contains all of \(K_n\) or misses it, so the refinement is the pullback of a marked cover of \(T/K_n\). In particular the displayed map is injective.

Conversely, given a compatible sequence of \v{C}ech classes on the quotients, evaluate at such a cover of \(T/K_n\) and map the value along the refinement to the original nerve. For two choices, pull both covers to a common deeper quotient by the bonding maps and take their intersection refinement, marking the intersection of the two marked members. Compatibility gives the same value for both choices, since the two refinement maps into the original cover induce the same homomorphism. The same argument with a pair of comparable covers gives compatibility with refinement. This construction inverts pullback on compatible families.

We next justify replacing each quotient\textquotesingle s \v{C}ech groups by classical groups. The quotient \(T/K_n\) is the pushout of the diagram
\[
\bigsqcup_i\mathbb R^d\ \longleftarrow\ \bigsqcup_i F_{i,n}\ \longrightarrow\ \{*\}.
\]

A saturated set containing \(K_n\) already contains a neighborhood of \(p\), so openness can be checked on individual sheets. When all traces are empty, \(p\) is isolated and the point \(*\) accounts for that isolated component. The left arrow is a subcomplex inclusion, and the pushout is a CW complex with \(*\) a vertex.

In the pushout all points of a trace have the same image. To compare two nested traces we would like to distinguish their individual components. Inserting a cylinder records a separate path for each point in a trace while preserving the homotopy type.

Form the double mapping cylinder by inserting \(I\times F_{i,n}\) between each sheet and \(*\). Its map to the pushout collapsing the inserted intervals is a homotopy equivalence because the left arrow is a cofibration. There is a second map, collapsing each Euclidean sheet to a vertex \(v_i\) while keeping the cylinders. Its target is
\[
G_n=\left(\{*\}\sqcup\bigsqcup_i\{v_i\}
\sqcup\bigsqcup_i(I\times F_{i,n})\right)\big/\big((0,x)\sim v_i,\ (1,x)\sim *\big).
\]

Each \(\mathbb R^d\to\{v_i\}\) is a homotopy equivalence, and the maps on the traces and the common vertex are identities. The second map is therefore a homotopy equivalence by homotopy invariance of the double mapping cylinder under objectwise homotopy equivalences. Both equivalences are pointed at the common vertex \(*\), a subcomplex in all three spaces. As the basepoint inclusions are cofibrations, these equivalences are pointed homotopy equivalences.

Both maps commute with enlarging the traces. This is the advantage of retaining the intermediate cylinder. No choice of an inverse homotopy equivalence has to commute strictly from one level to the next. Thus the induced identifications on \(\pi_k\) respect the bonding maps. In particular, for \(x\in F_{i,j}\subseteq F_{i,n}\), the meridian \(m_x(t)=[t,x]\) from \(v_i\) to \(*\) maps to the same meridian with the same parameter.

Cut each cylinder at its midpoint. For a nonempty trace the two halves are simplicial cones on its triangulation. Gluing these double cones at \(*\) in the weak topology, with an isolated \(v_i\) for each empty trace, gives the quotient topology of \(G_n\). Indeed, the topology on each cylinder is determined by its closed prisms, since the triangulation of the trace is locally finite. Hence \(G_n\) is a polyhedron and a compact subset lies in a finite subcomplex. We need no common triangulation across levels.

Consequently \(T/K_n\) has the pointed homotopy type of a polyhedron and admits a constant expansion in the pointed homotopy category. Here an expansion describes maps into pointed polyhedra by a system of such spaces. A constant system on a polyhedral model suffices when we already have the pointed homotopy type of a polyhedron.

The quotient itself is a paracompact Hausdorff CW complex, so all of its open covers are normal and there are subordinate partitions of unity. The nerves of its marked covers also give a pointed expansion {[}MS, Appendix 1, Section 3.1, Corollary 1, p. 325, and Section 3.2, Theorem 8 and Remark 2, pp. 328--329{]}. The two expansions are uniquely isomorphic in the pro-category compatibly with their structure maps {[}MS, Chapter I, Section 2.1, Remark 2, p. 19{]}. Apply \(\pi_k\) and take inverse limits. The map from the constant system to the nerves has components given by the pointed maps of Section 1, using normality for the adjustment at the marked vertex. Thus the resulting isomorphism is the comparison itself. The same argument by interpolation as in Section 1 gives naturality for the bonding maps. This proves the identification above. In particular \(\Psi_k^T(b)\) corresponds to \(((Q_n)_*b)_n\).

\textbf{6.2. Accessible components.} We now compare the two neighborhood bases that actually occur when we change the topology. Start with the basis \((K_n)\) in \(X\) and let \(K'_n\) be the path component of \(p\) in \(K_n\). Call a component of \(F_{i,n}\) accessible if one of its points, viewed in the sheet, can be joined to \(p\) in \(K_n\). The trace is a locally finite polyhedron, so its components are path connected and open. Accessibility holds for all points of such a component or for none. The trace of \(K'_n\) is therefore a clopen union of components, hence a subcomplex. In particular \(K'_n\) is closed in \(Z\).

The path component of \(p\) in \(\operatorname{int}_X K_n\) is open in \(Z\), is contained in \(K'_n\) and contains \(K'_{n+1}\). Every basic neighborhood of \(p\) in \(Z\) contains some \(K'_n\), by taking \(K_n\) inside the corresponding open neighborhood in \(X\). Thus \((K'_n)\) is a closed neighborhood basis to which 6.1 applies. Indeed, each closed trace cube is connected, so it is retained in full or discarded in full. The relation
\[
Q_n^X u=\bar u_n Q_n^Z
\]

defines a map of quotients. In the cylinder models it is represented by the inclusion \(G'_n\hookrightarrow G_n\), where \(G'_n\) keeps precisely the accessible trace components and all vertices.

This inclusion induces injections on based homotopy groups. In any sheet with accessible meridians, send every other meridian to a chosen accessible one, preserving its parameter. Collapse sheets with no accessible meridian to \(*\). This map to \(G'_n\) is continuous by the clopen decomposition of each trace and is the identity on the component of \(*\) in \(G'_n\). The remaining vertices there are isolated.

Surjectivity at a single level is a different matter. For example, two meridians of a sheet belonging to distinct components of the trace can form a loop by traversing one in reverse. We must explain why a class that persists through all finer levels can be represented using accessible components alone.

\textbf{Finite support at a level.} Fix \(k\ge1\) and a compatible family \(a_n\in\pi_k(G_n,*)\). For a representative sphere it is easy to list the components it meets, but this list can change under homotopy. We need a smallest set determined by the class itself. To test whether a component is needed we will replace its meridians. Both endpoints of every meridian must stay fixed, and repeated replacements must be consistent.

Add an auxiliary edge \(e_i\) from \(v_i\) to \(*\) in every sheet, even for an empty trace. Let \(j_n:G_n\hookrightarrow\widehat G_n\) denote the inclusion and set \(\hat a_n=(j_n)_*a_n\). The bonding maps extend by preserving all auxiliary edges. For any set \(D\) of trace components, with sheet indices understood, define \(P_D\) on \(\widehat G_n\) to fix the vertices, the auxiliary edges and all meridians in \(D\). It sends each remaining meridian in sheet \(i\) to \(e_i\) with unchanged parameter. These are continuous maps, again by the clopen decomposition and the quotient description. They satisfy
\[
P_D P_E=P_{D\cap E}.
\]

The auxiliary edges give every replacement in a sheet the same destination, which explains the intersection in this identity. A sphere representing \(\hat a_n\) has image in a finite subcomplex, so some finite \(D\) satisfies \((P_D)_*\hat a_n=\hat a_n\). Choose such a \(D_n\) of least cardinality. Intersecting it with any other set fixing \(\hat a_n\) gives a subset still fixing the class. Minimality forces the intersection to be \(D_n\). Thus \(D_n\) is contained in every set fixing the class.

We need only one direction of compatibility of the minimal sets. Every component needed at level \(n\) must contain some component needed at level \(n+1\). Several fine components can merge at a coarser level, so we keep the direction of this implication explicit.

Write \(\tau\) for the map sending each finer trace component to the coarser component containing it, and \(g:\widehat G_{n+1}\to\widehat G_n\) for the bonding map. On each meridian and auxiliary edge we have
\[
gP_{D_{n+1}}=P_{\tau(D_{n+1})}gP_{D_{n+1}}.
\]

Applying this to \(\hat a_{n+1}\) shows that \(\tau(D_{n+1})\) fixes \(\hat a_n\). Hence \(D_n\subseteq\tau(D_{n+1})\). In particular, each needed component has a successor in the same sheet.

Starting with any component in \(D_n\), choose a nested sequence of successors, one at each finer level. Choose a point in each and join successive points inside the earlier component. The path obtained by concatenating these paths on intervals accumulating at time \(1\) stays in \(K_n\). Its tail from level \(j\) lies in \(K_j\), so setting its endpoint equal to \(p\) gives continuity at \(1\). Every component in \(D_n\) is therefore accessible.

\textbf{Removing the auxiliary edges.} The proof of accessibility took place in \(\widehat G_n\). We must return to \(G_n\) without introducing new essential loops along the auxiliary edges. Let \(h\) represent \(a_n\). There is a based homotopy \(j_nh\simeq P_{D_n}j_nh\). Map \(\widehat G_n\) back to \(G_n\) by fixing all original meridians and sending \(e_i\) to an accessible meridian whenever possible. If the trace is nonempty but has no accessible component, use any one meridian of that sheet. Choose the meridians through vertices of the trace triangulations. For an empty trace collapse \(e_i\) and its isolated original vertex to \(*\). This return map fixes the entire base component of \(G_n\), so the first end of the resulting homotopy is \(h\).

At the second end the image lies in the base component of \(G'_n\) together with at most one selected meridian for each nonempty sheet trace having no accessible component. In this subspace each extra meridian meets the base component only at \(*\) and has free endpoint \(v_i\). Contract them to \(*\) fixing the base component. These contractions are continuous together by the CW topology, or one can restrict to the finitely many extra meridians used by the compact image. Thus \(a_n\) has a preimage in \(\pi_k(G'_n,*)\). Write \(a'_n\) for this preimage. The image of \(a'_{n+1}\) under the bonding map and \(a'_n\) both map to \(a_n\) in \(\pi_k(G_n,*)\). By levelwise injectivity they coincide. This proves compatibility. By 6.1, \(u:Z\to X\) induces isomorphisms on all positive \v{C}ech homotopy groups.

\textbf{Returning to the core.} The path component \(Z_0\) of \(p\) is clopen in \(Z\). Covers separating it from its complement are cofinal, and their nerves have the same based homotopy groups as the nerves restricted to \(Z_0\). Conversely any cover of \(Z_0\) extends by adding the complement if it is nonempty. Hence \(Z_0\hookrightarrow Z\) induces \v{C}ech isomorphisms.

Take \(S=J\) in the construction of Section 5. Then \(C=Z_0\cap Z_{J^c}\). Retracting paths to \(p\) onto \(Z_{J^c}\) proves one inclusion, and the reverse follows from the definition. Each compact full sheet is a sphere containing \(p\), so \(Z_J\subseteq Z_0\). Pasting the contraction of \(C\) with the identity homotopy of \(Z_J\) on this closed cover gives a strong deformation retraction of \(Z_0\) onto \(Z_J\). By pointed homotopy invariance for normal covers, the composite \(Z_J\hookrightarrow Z_0\hookrightarrow Z\xrightarrow{u}X\) induces \v{C}ech isomorphisms.

This composite factors through \(i:A\hookrightarrow X\), so \(i\) induces surjections, and \(r\) gives a left inverse. This proves the remaining assertion of Proposition 5.1. Together with 4.4 it completes Theorem A.

\textbf{6.3. Proof of Theorem B.} Since \(u\) induces isomorphisms on both kinds of homotopy groups, naturality reduces the comparison to \(Z\). Write \(q_i\) also for \(q_i u\). Comparison on \(S^d\) is an isomorphism, so a class in the kernel of \(\Psi_d^Z\) has all degrees zero. By 4.2 it vanishes.

For surjectivity, write \(K_m,Q_m\) for a basis and quotient maps in \(Z\) as in 6.1. Let \(a=(a_m)\) be a compatible family. If a single classical class realizes \(a\), its image at level \(m\) must be \(a_m\). We first lift each individual \(a_m\) to some \(c_m\in\pi_d(Z,p)\). The lifts may depend on \(m\).

A section of the quotient at level \(m\) would require a continuous choice over its collapsed point. Compatibility gives us a weaker task. It suffices to factor one bonding map \(b_{jm}\) through \(Z\) by a map \(g:Z/K_j\to Z\) followed by \(Q_m\). Then \(g_*a_j\) will have the required image at level \(m\).

Set \(W=\operatorname{int} K_m\). By Proposition 3.2 and the \(d\)-dimensional extension in Section 5, choose a suitable open neighborhood \(V\subseteq W\). Choose open neighborhoods \(P_0,P\) of \(p\) with \(\overline{P_0}\subseteq P\subseteq\overline P\subseteq V\). Prescribe the constant \(p\) on \(\overline{P_0}\) and the identity on \(\partial P\), defining the data by the same formulas on disjoint open neighborhoods inside \(V\). Extend sheetwise into \(W\). Use the extension on \(\overline P\) and the identity on \(Z\setminus P\). The maps agree on \(\partial P\), giving a continuous map \(f:Z\to Z\). It is constant near \(p\) and only changes points within \(K_m\), with new values still in \(K_m\). Hence \(Q_m f=Q_m\).

Choose \(j\ge m\) with \(K_j\subset P_0\). Then \(f=gQ_j\) for a based map \(g:Z/K_j\to Z\). Since \(Q_j\) is onto, \(Q_m g=b_{jm}\). Thus \(c_m=g_*a_j\) satisfies \((Q_m)_*c_m=(b_{jm})_*a_j=a_m\).

To replace these separate lifts by one class, set
\[
z_i=\deg\big((\Psi_d^{S^d})^{-1}\check\pi_d(q_i)(a)\big),
\qquad S_m=\{i:Y_i\not\subseteq K_m\}.
\]

The integer \(z_i\) is defined directly from \(a\) and is independent of our lifts. The indices in \(S_m\) correspond to sheets with at least one open ball still visible in \(Z/K_m\). Even when the original coordinate map varies on \(K_m\), we can concentrate its entire degree on that ball.

For \(i\in S_m\) choose an open ball whose closure lies in \(Y_i\setminus K_m\). In sphere coordinates collapse the complement of the ball to \(\infty\) and identify the quotient with \(S^d\) with degree \(+1\). This based self-map is based homotopic to the identity by the degree classification. Postcomposing \(q_i\) gives a map \(h_i\simeq q_i\) that factors as \(\bar h_iQ_m\). By naturality and 6.1,
\[
z_i=\deg((\bar h_i)_*a_m)=\deg((h_i)_*c_m)=D_i(c_m)\qquad(i\in S_m).
\]

Apply 4.3 in \(Z\) to \(c_m\) with the open neighborhood \(\operatorname{int}K_m\). Every sheet in \(S_m\) fails to lie in that neighborhood. Hence only finitely many of the \(z_i\) on \(S_m\) are nonzero, all on compact full sheets. The sets \(S_m\) exhaust the indices because \(\bigcap_m K_m=\{p\}\). For any neighborhood \(O\) of \(p\), take \(K_m\subset O\). All sheets not contained in \(O\) have indices in this \(S_m\). Thus \(z\) satisfies both support conditions of 4.3 and is realized by one class \(b\).

It remains to check that \(b\) realizes the actual classes \(a_m\). We have a degree test for classes in \(Z\), so we make this check before applying the quotient.

Apply the self-map of \(Z\) that retains the sheets in \(S_m\) and collapses the others to \(p\). The images of \(b\) and \(c_m\) have identical degrees on \(S_m\) and zero degrees elsewhere, hence coincide by 4.2. Composing this endomorphism with \(Q_m\) leaves \(Q_m\) unchanged, since every discarded sheet lies in \(K_m\). Therefore \((Q_m)_*b=a_m\) for all \(m\), as required. \(\square\)

\subsection{7. Recognizing the homotopy type}\label{recognizing-the-homotopy-type}

Assume (L) and (P). By 4.4 the core \(A\) is homeomorphic to \(\mathbb H_d\). Under condition 2 of Theorem C, Proposition 5.1 gives a strong deformation retraction onto \(A\), proving condition 1. Conversely, a homotopy equivalence to \(\mathbb H_d\) forces path connectedness. It remains to recover a local property of \(X\) from this equivalence. The space \(\mathbb H_d\) is locally path connected, since at infinity we can retain all but finitely many spheres and take small open caps on the remaining ones. A round trip through a homotopy equivalence can move a point far from its original neighborhood. We need a way to detect a local failure by a homotopy class. A real function can jump by an integer at \(p\) and still be continuous modulo \(\mathbb Z\). This suggests using a circle-valued map. Write \(\mathbb T=\mathbb R/\mathbb Z\).

\newpage\textbf{Lemma 7.1.} Suppose \(X\) is a path connected normal \(T_1\) space and \(X\setminus\{p\}\) is locally path connected. If \(X\) is not locally path connected, there is a continuous map \(f:X\to\mathbb T\) with both of the following properties.

\begin{itemize}
\tightlist
\item
  The map \(f\) has no continuous real-valued lift. Hence it is not freely homotopic to any constant map.
\item
  For every locally path connected space \(Y\) and every continuous map \(h:Y\to X\), the composite \(f\circ h\) has a continuous real-valued lift.
\end{itemize}

\textbf{Proof.} For every open set, each of its path components is a neighborhood of each of its points other than \(p\). If this held at \(p\) as well, all path components of open sets would be open, which characterizes local path connectedness. Thus there exists an open neighborhood \(U\) of \(p\) in which the path component \(S\) of \(p\) contains no neighborhood of \(p\). Choose a continuous function \(u:X\to[0,1]\) with \(u(p)=1\) and with value zero on \(X\setminus U\). Define
\[
g(x)=\begin{cases}u(x)&x\in S,\\0&x\notin S,\end{cases}
\qquad f(x)=g(x)\bmod\mathbb Z.
\]

The restriction to \(S\) separates two effects. Points of \(U\setminus S\) approach \(p\) and witness the jump in \(g\). A path ending at \(p\) must, on its final segment, stay in \(S\) and hence cannot witness that jump.

In \(U\setminus\{p\}\) the path component of each point is a neighborhood of that point, so \(\partial S\subseteq (X\setminus U)\cup\{p\}\). The maps \(u\bmod\mathbb Z\) and \(0\) agree there, since \(u(p)=1\) and \(u=0\) outside \(U\). Pasting these two maps on \(\overline S\) and \(\overline{X\setminus S}\) proves continuity of \(f\). Since \(g(p)=1\) and \(g\) is zero off \(S\), the function \(g\) is discontinuous at \(p\).

For \(h:Y\to X\), take \(y\in h^{-1}(U)\). Its path component in \(h^{-1}(U)\) is open. If it meets \(h^{-1}(S)\), the entire component lies in \(h^{-1}(S)\). Hence \(\partial h^{-1}(S)\) lies in \(h^{-1}(X\setminus U)\), where \(u\circ h=0\). Thus \(g\circ h\) is continuous and gives the required lift.

The discontinuity of one choice of real values leaves open the possibility of a different continuous lift. Suppose such a lift \(v\) exists. For any \(x\in X\) take a path \(\gamma\) from \(p\) to \(x\). By the preceding paragraph, \((g-v)\circ\gamma\) is continuous and integer-valued and hence constant. It follows that \(g(x)-v(x)=g(p)-v(p)\) for all \(x\), forcing \(g\) to be continuous, a contradiction. The covering map of the circle has the homotopy lifting property, so a homotopy from any constant map to \(f\) would give a lift of \(f\). This proves the lemma. \(\square\)

\textbf{Homotopy domination.} Suppose \(X\) satisfies the separation and connectivity hypotheses of Lemma 7.1 and there are maps \(a:X\to Y\) and \(b:Y\to X\) with \(b\circ a\simeq\mathrm{id}_X\), where \(Y\) is locally path connected. If \(X\) fails to be locally path connected, let \(f\) be the map from the lemma. Then \(f\circ b\) lifts, and so does \(f\circ b\circ a\). By the homotopy lifting property, \(f\) lifts, a contradiction. Thus under the hypotheses above with a single exceptional point, homotopy domination by a locally path connected space implies local path connectedness. Taking \(Y=\mathbb H_d\) proves that condition 1 implies condition 2, even for an unbased equivalence.

\textbf{The cohomology criterion.} We next prove that \(\check H^1(X;\mathbb Z)=0\) is equivalent to the existence of a continuous real lift for every circle-valued map. We work directly with the nerves of open covers. For a cover \((U_i)_{i\in\Lambda}\), an integer cocycle \(c(i,j)\) satisfies on each nonempty triple intersection
\[
c(i,j)+c(j,k)=c(i,k).
\]

Repeated indices are allowed in triple intersections, so \(c(i,i)=0\) at every nonempty vertex and \(c(i,j)=-c(j,i)\) on every nonempty edge. Values on empty intersections impose no conditions. \v{C}ech cohomology is a direct limit under refinement. Thus vanishing of \(\check H^1(X;\mathbb Z)\) means that for every cover and every such cocycle there exist an open refinement \((V_a)_{a\in K}\), a refinement map \(r:K\to\Lambda\), and integers \(n_a\) such that
\[
V_a\subseteq U_{r(a)},\qquad V_a\cap V_b\ne\varnothing
\Longrightarrow c(r(a),r(b))=n_a-n_b.
\]

To interpret this formula, think of \(c(i,j)\) as the difference between two local real lifts of one circle-valued map. The integers \(n_a\) correct these lifts so that they agree. Refinement matters because an integer-valued continuous correction may be constant only locally.

Assume every circle-valued map lifts. Under condition 2, \(X\) is path connected and locally path connected and (L) gives \(\pi_1(X,p)=0\). The covering space lifting criterion therefore guarantees this assumption.

Given a cocycle, we must first realize it by differences of real functions. On a triple intersection the difference \(c(i,k)-c(j,k)\) already has the desired value, independently of \(k\). We average over the available \(k\) to avoid choosing one discontinuously. Set unused values on empty intersections to zero. Metrizability gives a subordinate locally finite partition of unity \((\rho_k)\). Define continuous real-valued functions
\[
u_i(x)=\sum_{k\in\Lambda}\rho_k(x)c(i,k).
\]

If \(x\in U_i\cap U_j\), every nonzero term has \(x\in U_k\), so
\[
u_i(x)-u_j(x)
=\sum_k\rho_k(x)\big(c(i,k)-c(j,k)\big)
=c(i,j).
\]

Thus reducing each \(u_i\) modulo the integers on \(U_i\) gives local maps that paste to a continuous circle-valued function \(f\) on the whole space. Take a continuous real-valued lift \(g\). For each \(x\), choose \(r(x)\) with \(x\in U_{r(x)}\) and set
\[
n_x=u_{r(x)}(x)-g(x)\in\mathbb Z.
\]

The difference \(u_{r(x)}-g\) takes integer values on \(U_{r(x)}\). Since a continuous integer-valued function is locally constant, there is an open neighborhood \(V_x\subseteq U_{r(x)}\) where the difference is constantly \(n_x\). Taking all points as the new index set gives an open refinement \((V_x)\). Subtraction on \(V_x\cap V_y\) gives \(c(r(x),r(y))=n_x-n_y\).

The converse does not even require normality or paracompactness. Assume the vanishing criterion above and take any continuous map \(f:X\to\mathbb R/\mathbb Z\). The nerve assigns a single integer to an edge, even if the intersection has many components. To ensure a single value, bound the oscillation of the local lifts. Near each point \(i\in X\), take a continuous real-valued branch \(g_i\) and shrink its domain to an open set \(U_i\) such that
\[
|g_i(x)-g_i(i)|<1/5\qquad(x\in U_i).
\]

On every nonempty intersection \(U_i\cap U_j\), the difference \(g_i-g_j\) takes integer values, and its values at any two points differ by less than \(4/5\). Thus it is a single integer \(c(i,j)\). This uses no connectedness assumption on the intersection. On empty intersections take zero. The cocycle identity on triple intersections follows by subtraction. Take a refinement on which the cocycle becomes a coboundary. On \(V_a\cap V_b\) the difference of \(g_{r(a)}-n_a\) and \(g_{r(b)}-n_b\) equals \(c(r(a),r(b))-(n_a-n_b)=0\). These local lifts paste to a global continuous lift.

We have shown that condition 2 implies condition 3. Under condition 3 the space is path connected, and the lifting property just proved excludes the obstruction of Lemma 7.1. Thus condition 3 implies condition 2. This completes Theorem C. \(\square\)

\textbf{Example 7.2.} We construct a path connected space satisfying (L) and (P) for which condition 1 of Theorem C fails. First prepare one extra sheet. Adjoin \(p\) to one copy of \(\mathbb R^d\) with coordinates \((s,y)\), giving \(p\) the neighborhood basis
\[
U_n=\{p\}\cup\{s>n\}\cup\bigcup_{k\ge n} B\bigl((-k,0),1/(4n)\bigr),\qquad n=1,2,\ldots
\]

The right half-spaces provide paths to \(p\). The small balls far to the left put points close to \(p\) that cannot reach it inside \(U_n\). The dependence of the radius on \(n\) allows us to shrink neighborhoods with their closures, as needed for regularity.

The balls, indexed by integers \(k\), form a locally finite family in the Euclidean part. The radii strictly decrease with \(n\), so \(\overline{U_{n+1}}\subset U_n\). Bounded Euclidean neighborhoods eventually miss the \(U_n\), and bounded closed Euclidean balls remain closed. Hence the space is regular, Hausdorff and second countable, thus metrizable.

Each indicated ball is clopen in \(U_n\) since its Euclidean boundary misses \(U_n\) and \(U_{k+1}\) misses the ball. The path component of \(p\) in \(U_n\) is precisely \(\{p\}\cup\{s>n\}\), as one may follow a ray to the right. This component contains no neighborhood of \(p\), since every \(U_m\) with \(m\ge n\) still contains balls on the left. The whole space is path connected but fails to be locally path connected at \(p\).

To show that the extra sheet leaves the classical groups unchanged, it suffices to contract its path refinement. In the path refinement these components form a neighborhood basis at \(p\). For \(0\le t<1\) translate by \((s,y)\mapsto(s+t/(1-t),y)\), fixing \(p\). At time one take the constant map to \(p\). This is a based contraction of the refinement. Continuity at time one follows from a local lower bound on \(s\) near each finite point, and continuity at \(p\) follows from the fact that every positive translation takes each right half-space into itself.

Take the finite wedge with \(\mathbb H_d\) at \(p\), using distance through \(p\) between the two closed summands. After deletion of \(p\) we still have countably infinitely many Euclidean sheets. The extra full sheet is noncompact. For instance, the complement of \(U_1\) in it is unbounded in Euclidean coordinates and hence cannot be compact.

For any based sphere in the wedge, compose on the entire domain with the retraction to the added summand and lift that composite to its path refinement. Using the entire domain matters. The sphere is locally path connected, while an arbitrary closed preimage in it need not have that property. Apply the contraction on the closed preimage of that summand and keep the original map on the closed preimage of \(\mathbb H_d\). They agree over \(p\), so pasting and forgetting the refinement gives a based homotopy into \(\mathbb H_d\). Thus inclusion is surjective on every positive homotopy group and the retraction makes it injective.

By {[}EK{]} the wedge satisfies (L) and (P). Local path connectedness would pass to the added summand by retraction. Theorem C therefore rules out a homotopy equivalence with \(\mathbb H_d\).

\newpage\subsection{8. Formalization and methods}\label{formalization-and-methods}

The Lean 4.36.0 companion fixes a mathlib revision and takes \(d=b+3\). The type named PositivePi with index \(k\) has degree \(k+1\). The following names omit the common prefix EarringAudit. The three main theorems are grouped here by mathematical content. Several declarations together supply each statement.

\begingroup\small\begin{description}[leftmargin=3em,font=\sffamily\bfseries\color{detail}]
\item[A] \texttt{Solution.original}, \texttt{Kernel.product\_iff}, \texttt{Joint.both\_core}, \texttt{Joint.single\_embedding}.
\item[B] \texttt{Kernel.unique\_degree}, \texttt{Kernel.top\_group}, \texttt{Joint.comparison}.
\item[C] \texttt{Joint.classification}, \texttt{Joint.cech\_classification}.
\item[5.1] \texttt{Joint.through\_core}, \texttt{Joint.strong\_retraction}.
\end{description}\endgroup

The principal entry point is EarringJointChecks. The archived replay covers 576 modules and 13,349 declarations, including the adapted sphere library from the homotopy-groups-lean project {[}F{]}. The permitted dependencies are propositional extensionality, classical choice and quotient soundness. Theorem C uses the covering-cocycle formulation of Section 7. The statement to look for in the formal proof is the existence, after refinement, of integers whose differences give the pulled-back cocycle.

To locate a conclusion in the formalization, start with the corresponding entry above and substitute \(d-3\) for \(b\). For example, the comparison in degree \(d\) uses index \(d-1\) in PositivePi. We have reorganized the planar and category arguments in Section 2 and the order of the lemmas in Sections 4--6. The verification record covers the listed declarations and their dependencies. Example 7.2 is proved only in the text.

\subsection{Acknowledgments}
I thank my classmate Haoyu Zhang (Peter) for technical guidance and support with the computing aspects of this research. I am grateful to Yuetong Zhao, one of my earliest mathematics teachers, for introducing me to mathematics. I also thank my classmate Zishuo Jiang for providing basic hardware for this project.

I thank the developers and contributors of Lean and mathlib for the tools and mathematical libraries used in the formalization. I also thank the contributors to the homotopy-groups-lean project {[}F{]}, whose proofs concerning the homotopy groups of spheres were adapted for the companion code.

\textbf{AI assistance and review status.} OpenAI ChatGPT and Codex were used to develop proofs, write and test Lean code, search the literature, compare theorem statements, and draft, translate and revise this manuscript. \textbf{The author has not yet completed a full review of the proofs and does not yet fully understand all of them.} Machine verification applies to the Lean declarations. Originality and the correspondence between the formal statements and their mathematical interpretation require independent assessment.

\newpage\subsection{References}\label{references}

\begingroup\small\raggedright
\begin{description}[style=multiline,align=left,leftmargin=2.7em,labelwidth=2.5em,itemsep=.20em]
\item[{[AB]}] J. K. Aceti and J. Brazas. \href{https://doi.org/10.2140/pjm.2023.322.221}{Elements of higher homotopy groups undetectable by polyhedral approximation}. Pacific J. Math. 322 (2023), no. 2, 221--242.
\item[{[B]}] J. Brazas. \href{https://arxiv.org/abs/2501.15730v2}{The \v{C}ech homotopy groups of a shrinking wedge of spheres}. Monatsh. Math. 208 (2025), 255--272.
\item[{[EK]}] K. Eda and K. Kawamura. \href{https://doi.org/10.4064/fm-165-1-17-28}{Homotopy and homology groups of the $n$-dimensional Hawaiian earring}. Fund. Math. 165 (2000), no. 1, 17--28.
\item[{[F]}] V. Ilin and contributors. \href{https://github.com/Vilin97/homotopy-groups-lean}{Homotopy Groups in Lean} (software). The accompanying \texttt{vendor/hopf} manifests identify the upstream revision as \texttt{c66523531ff1}.
\item[{[H]}] A. Hatcher. \href{https://pi.math.cornell.edu/~hatcher/AT/AT.pdf}{Algebraic Topology}. Cambridge University Press, 2002.
\item[{[K]}] A. S. Kechris. \href{https://doi.org/10.1007/978-1-4612-4190-4}{Classical Descriptive Set Theory}. Graduate Texts in Mathematics 156, Springer, 1995.
\item[{[Ko]}] M. R. Koushesh. \href{https://doi.org/10.1016/j.topol.2006.08.005}{On one-point metrizable extensions of locally compact metrizable spaces}. Topology Appl. 154 (2007), 698--721.
\item[{[MS]}] S. Marde\v{s}i\'{c} and J. Segal. \href{https://shop.elsevier.com/books/shape-theory/mardesic/978-0-444-86286-0}{Shape Theory. The Inverse System Approach}. North-Holland Mathematical Library 26, North-Holland, 1982.
\item[{[P]}] J. Brazas. \href{https://www.wcupa.edu/sciences-mathematics/mathematics/jBrazas/documents/lpccoreflection_51622.pdf}{The locally path-connected coreflection}. Expository notes, 16 May 2022.
\item[{[S]}] E. Specker. Additive Gruppen von Folgen ganzer Zahlen. Portugaliae Math. 9 (1950), 131--140. \href{https://doi.org/10.1007/978-3-0348-9259-9_5}{Reprinted in Ernst Specker Selecta}, Birkh\"auser, 1990, 61--70.
\end{description}
\endgroup

\end{document}